\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={The Bayer--Macr\`i--Toda inequality in Picard rank one}}
\numberwithin{equation}{section}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\HH}{\widetilde H}
\newcommand{\XX}{\widetilde X}
\DeclareMathOperator{\ch}{ch}

\DeclareMathOperator{\Ext}{Ext}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{The Bayer--Macr\`i--Toda inequality in Picard rank one}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip

\begin{abstract}
We give counterexamples to both original Bayer--Macr\`i--Toda
inequalities on smooth projective Calabi--Yau threefolds of Picard
number one that are not simply connected. On each of Braun's three
free quotients associated with the 24-cell, we find a primitive ample
divisor whose normalization is a smooth del Pezzo surface of degree
four. Pushing forward the
structure sheaf of the normalization gives a spherical sheaf.
At a twist of half the divisor class this sheaf is tilt-stable at
every positive scale. Its Chern character agrees with that of the
dualizing sheaf of the divisor, which is also spherical but becomes
unstable at small scale. Both bounds fail for the pushforward at
the same rational twist and polarization.
\end{abstract}

\section{Introduction}\label{sec:intro}

An ample divisor remains ample under finite \'etale pullback, even
when every irreducible component of the pullback has an anti-ample
normal bundle. We use this phenomenon to construct counterexamples to both
original bounds of Bayer, Macr\`i\ and Toda~\cite{BMT} on the third
twisted Chern character of a tilt-stable object of slope zero.

The exceptional plane in Schmidt's example on the blow-up of $\PP^3$
at a point~\cite[Theorem~3.1]{Sch} and the plane in Koseki's
Calabi--Yau example~\cite[Proposition~A.1]{Kos} have normal bundles
$\OO_{\PP^2}(-1)$ and $\OO_{\PP^2}(-3)$, respectively. Both planes
can be contracted to a point. More generally, suppose a birational
morphism of projective threefolds contracts an effective divisor $T$
on the smooth source to a point and $-T$ is relatively ample.
Martinez and Schmidt~\cite[Theorem~1.1]{MS} proved that $\OO_T$ then
violates the inequality for a suitable polarization. In Picard rank
one every nonzero effective divisor is ample, ruling out such contractions.

Braun's three free quotients of the 24-cell hypersurface~\cite{Br}
have Picard number one and nontrivial fundamental group. On each
quotient we find an integral ample divisor $S$ whose pullback to the
degree-$24$ cover splits into smooth del Pezzo surfaces. Restricting
the covering map to any component gives the normalization $f\colon D\to S$.
Viewed as sheaves on the threefold, $f_*\OO_D$ and the dualizing
sheaf $\omega_S$ have the same Chern character. At a twist of half
the class of $S$, only $f_*\OO_D$ remains tilt-stable as the
polarization shrinks. Its third twisted Chern character is $1/6$,
while both proposed upper bounds tend to zero.

\paragraph{Conventions.}
We work over $\CC$. A Calabi--Yau threefold $X$ is smooth, connected
and projective, with $K_X\simeq\OO_X$ and
$H^1(X,\OO_X)=H^2(X,\OO_X)=0$. This definition does not require
simple connectivity. We write $\equiv$ for numerical
equivalence and $\rho(X)$ for the rank of the lattice of integral
divisors modulo this relation. Primitivity refers to this lattice.
We identify divisors with their classes in intersection products,
and top-degree classes with their integrals. We use integral Chern
classes and the rational cohomological Chern character, with
$\ch_j$ in degree $2j$. A coherent sheaf $F$ on $X$ is spherical
if $\Ext_X^j(F,F)$ is one-dimensional for $j=0,3$ and vanishes
otherwise.

Let $H$ be an integral ample divisor class, $V=H^3$, and $B=\beta H$
with $\beta\in\mathbb Q$. For $F$ in the bounded derived category
of coherent sheaves on $X$, put $\ch^B(F)=e^{-B}\ch(F)$ and write
\[
 r(F)=\ch_0(F),\qquad m(F)=H^2\ch_1^B(F),\qquad
 d(F)=H\ch_2^B(F),\qquad e(F)=\int_X\ch_3^B(F).
\]
\newpage
For a torsion-free sheaf of positive rank the twisted ordinary
slope is $\mu_B=m/(Vr)$. Slope semistability requires every
subsheaf of smaller positive rank to have slope at most that of the
sheaf. Let $\mathcal T_B$ consist of sheaves all of whose positive-rank
torsion-free quotients have $\mu_B>0$. Let $\mathcal F_B$ consist
of torsion-free sheaves all of whose nonzero subsheaves have
$\mu_B\le0$. The tilted heart $\mathcal B_B$ consists of complexes
whose only possibly nonzero ordinary cohomology sheaves are
$\mathcal H^{-1}\in\mathcal F_B$ and $\mathcal H^0\in\mathcal T_B$.
In particular $m\ge0$ on $\mathcal B_B$.

For $\alpha>0$ put $\omega=\sqrt3\alpha H$ and use the tilt slope
\[
 \nu_\alpha(F)=\frac{d(F)-\alpha^2Vr(F)/2}{m(F)}
 \quad\text{if }m(F)>0,\qquad
 \nu_\alpha(F)=+\infty\quad\text{if }m(F)=0 .
\]
Tilt stability means $\nu_\alpha(F)<\nu_\alpha(Q)$ in every short
exact sequence $0\to F\to E\to Q\to0$ in $\mathcal B_B$ with
$F,Q\ne0$. Semistability uses $\le$. This is the convention of
\cite[\S2]{MS}. The slope differs from that of \cite[\S3.2]{BMT}
by a positive factor.

At tilt slope zero, the strong and weak inequalities of
\cite[Conjectures~1.3.1 and~3.2.7]{BMT} read, respectively,
\begin{equation}\label{eq:bounds}
 e(E)\le\frac{\alpha^2}{6}m(E),\qquad
 e(E)<\frac{3\alpha^2}{2}m(E).
\end{equation}
The first concerns tilt-stable objects. The formulation of the
second in \cite[\S3.2]{BMT} applies to tilt-semistable objects. We allow real scales
as in \cite[\S2]{BMS} and give a counterexample with $\omega$ and
$B$ both rational as in the original formulation.

\begin{theorem}\label{th:main}
Let $X$ be any of Braun's three free quotients of the general
invariant anticanonical hypersurface associated with the 24-cell
\cite[\S5.1]{Br}. Then $X$ is a Calabi--Yau threefold with
$\rho(X)=1$ and is not simply connected. It admits a primitive
ample class $H$ with $H^3=c_2(X)H=4$. The unique divisor $S\in|H|$
is integral and nonnormal. Its normalization $f\colon D\to S$ is a smooth del Pezzo
surface of degree four. Let $i\colon S\hookrightarrow X$ be the
inclusion. The spherical sheaf $E=i_*f_*\OO_D$ is tilt-stable
at $B=H/2$ for every $\alpha>0$, with
\[
 (r(E),m(E),d(E),e(E))=(0,4,0,1/6).
\]
Thus $\nu_\alpha(E)=0$. At $\omega=H/4$ the bounds $1/72$ and
$1/8$ in \eqref{eq:bounds} both fail.
\end{theorem}

\begin{theorem}\label{th:comparison}
With the notation of Theorem~\ref{th:main}, put $A=i_*\OO_S(H)$,
the direct image of the dualizing sheaf of $S$ by adjunction.
Then $A$ is spherical and $\ch(A)=\ch(E)=e^H-1$. At $B=H/2$ it is
tilt-stable for $\alpha>1/2$, strictly tilt-semistable for
$\alpha=1/2$, and unstable for $0<\alpha<1/2$.
\end{theorem}

Section~\ref{sec:geometry} identifies the normalization.
Section~\ref{sec:pair} computes the Chern characters and self-extensions.
Section~\ref{sec:stability} proves a stability criterion for finite
\'etale pushforwards and applies it to $E$. We then determine the
wall for $A$.
Section~\ref{sec:consequences} compares the result with the divisor
criterion of \cite{MS} and gives a lower bound on a correction term.
The construction does not settle the case of simply connected
Calabi--Yau threefolds of Picard number one.

\section{The boundary of the 24-cell quotient}\label{sec:geometry}

We use Braun's construction of three free quotients of the same
hypersurface. The relevant feature is that the group identifies all
the boundary divisors. Braun, Candelas and de la Ossa
\cite[\S3.3]{BCO} computed $H^3=c_2(X)H=4$ for the primitive
polarization. We recover these numbers below while identifying the
normalization of the boundary divisor.

\paragraph{The lattice and the pencil.}
With $\varepsilon_1,\ldots,\varepsilon_4$ the standard basis of $\RR^4$,
put
\[
 N=\bigl\{x\in\ZZ^4:\textstyle\sum_{i=1}^4 x_i\in2\ZZ\bigr\},
 \qquad
 \mathcal R=\{\,\pm\varepsilon_i\pm\varepsilon_j:1\le i<j\le4\,\}.
\]
The two signs are independent. The convex hull $\nabla$ of $\mathcal R$
is the 24-cell. This is the root lattice description in
\cite[\S2 and Table~1]{Br}. The dual lattice and polar polytope,
using the Euclidean pairing, are
\[
 M=\ZZ^4\cup\bigl((\tfrac12,\tfrac12,\tfrac12,\tfrac12)+\ZZ^4\bigr),
 \qquad
 \Delta=\{y\in\RR^4: |y_i|+|y_j|\le1\text{ for all }i\ne j\}.
\]
The vertices of $\Delta$ are the eight vectors $\pm\varepsilon_i$
and the sixteen vectors $(\pm\tfrac12,\ldots,\pm\tfrac12)$.
Indeed $\Delta$ consists of the cube $[-1/2,1/2]^4$ and a pyramid
of height $1/2$ on each facet. If $|y_i|>1/2$, every other coordinate
has absolute value at most $1-|y_i|$.

Let $P$ be the toric fourfold for the fan of cones over the proper
faces of $\nabla$, including the zero cone. Write $T_v$ for the prime
divisor corresponding to the ray generated by $v\in\mathcal R$.
The fan is the normal fan of $\Delta$ with inward normals.
The toric boundary $\sum_v T_v$ represents the ample Cartier divisor
$-K_P$ with polytope $\Delta$. We use the orbit--cone correspondence,
the divisor of a character and the monomial description of sections
as in \cite[Theorem~4.24, Corollary~5.15 and Proposition~5.33]{Tel}.

On the dense torus, denote the character with exponent $a\in M$ by
$\chi^a$. Let $\XX$ be the anticanonical hypersurface given there by
\begin{equation}\label{eq:pencil}
 \lambda+\sum_{a\in\operatorname{Vert}(\Delta)}\chi^a=0
\end{equation}
for a general $\lambda\in\CC$. Braun constructs this pencil in
\cite[\S4.1, (32)--(37)]{Br}. We use the following geometric results
of \cite[\S\S3.4--4.2, \S5.1 and Table~3]{Br}. The hypersurface is
smooth and connected and avoids the torus fixed points, which are the
singular locus of $P$. Each of the three groups $G$ specified in
\cite[(50)--(54)]{Br} acts simply transitively on $\mathcal R$ and
freely on $\XX$. Their isomorphism types are
\begin{equation}\label{eq:groups}
 \mathrm{SL}_2(\mathbb F_3),\qquad
 (\ZZ/3)\rtimes(\ZZ/8),\qquad
 (\ZZ/3)\times Q_8 ,
\end{equation}
where a generator of $\ZZ/8$ acts by inversion and $Q_8$ is the
quaternion group of order eight. The choice of subgroup in
\cite[(50)]{Br} matters for the first group.

For any one of these actions,
$\pi\colon\XX\to X=\XX/G$ is a finite \'etale Galois cover of degree
$24$. The quotient is a smooth projective Calabi--Yau threefold with
$h^{1,1}(X)=h^{2,1}(X)=1$. In particular $\rho(X)=1$.
The trivialization of $K_{\XX}$ by the residue of the logarithmic
volume form divided by the left side of \eqref{eq:pencil} descends to
$X$. The generators in \cite[(4)--(7), (50)--(54)]{Br}
have determinant one on the lattice. Indeed $g_3^3=I$ forces $\det(g_3)=1$. The other
generators satisfy $g_4^2=g_8^4=i^2=j^2=-I$ in Braun's notation,
so their eigenvalues occur in nonreal conjugate pairs. The connected cover shows that $X$ is not simply connected.

\begin{lemma}\label{lem:boundary}
The divisors $D_v=T_v|_{\XX}$ are smooth and their union has simple
normal crossings. For $\HH=\sum_v D_v=(-K_P)|_{\XX}$ one has
\[
 \HH^3=96,\qquad \HH^2D_v=4,\qquad
 \OO_{D_v}(D_v)\simeq\OO_{D_v}(-\HH).
\]
\end{lemma}
\begin{proof}
We check that $\XX$ meets each boundary orbit transversely whenever
it meets it at all. For an orbit corresponding to a nonzero cone,
let $F$ be the dual face of $\Delta$ on which the ray generators
of the cone pair to $-1$. Trivializing by the monomial of a vertex
$a_0\in F$, the restricted equation is
\begin{equation}\label{eq:face}
 \sum_{a\in\operatorname{Vert}(F)}\chi^{a-a_0}=0 .
\end{equation}
This follows from the orders $1+\langle a,v\rangle$ of the
anticanonical monomials along $T_v$. The term indexed by the origin
vanishes on the orbit. For a vertex the equation has no solution.
For an edge or a triangular face the vertices are affinely independent.
Consequently the value and the logarithmic differential of the sum
cannot both vanish, as that would give an affine dependence with
nonzero coefficients.

Each facet of $\Delta$ is an octahedron. For example, the one with
$y_1+y_2=-1$ has vertices $-\varepsilon_1,-\varepsilon_2$ and
$(-1/2,-1/2,\pm1/2,\pm1/2)$. Write its vertices as
$c\pm u_i$ for $1\le i\le3$, with $u_1,u_2,u_3$ linearly independent.
At a zero of \eqref{eq:face} put $b_i^\pm=\chi^{c\pm u_i-a_0}$
evaluated there. Only vertex differences are used as characters.
The logarithmic differential at this zero is
$\sum_i(b_i^+-b_i^-)u_i$. If it vanished, each opposite pair would
have equal values. The three products $b_i^+b_i^-$ are all the same
nonzero value of $\chi^{2c-2a_0}$. The sum in \eqref{eq:face} would
therefore be twice the sum of three signed copies of a single
nonzero number, a contradiction. This proves transversality. The
toric boundary is a union of coordinate hyperplanes locally on the
smooth locus of $P$, which gives the asserted normal crossings on $\XX$.

The Euclidean volume of $\Delta$ is $1+8/8=2$, and $M$ has covolume
$1/2$. Comparing the leading term of the lattice count for
$k\Delta\cap M$ with that of the Hilbert polynomial gives
\[
 \HH^3=(-K_P)^4=4!\,\frac{2}{1/2}=96 .
\]
Transitivity yields $\HH^2D_v=96/24=4$.

For $w\ne v$, the divisors $D_v$ and $D_w$ can meet only when
$v\cdot w=1$. Indeed $\XX$ avoids the fixed points, so a common
orbit corresponds to a cone of dimension at most three. The two
vertices then belong to an edge or a triangle of $\nabla$. Adjacent
roots have inner product one, as follows directly from $\mathcal R$.
Regard $v$ also as a character exponent in $M$. The principal divisor
of $\chi^v$ gives $\sum_w(v\cdot w)D_w\sim0$ on $\XX$, where $\sim$
denotes linear equivalence. Upon restriction to $D_v$, the term
indexed by $v$ has coefficient two and every other term meeting
$D_v$ has coefficient one. Thus $(D_v+\HH)|_{D_v}\sim0$.
\end{proof}

\begin{lemma}\label{lem:quotient}
Fix $v\in\mathcal R$, set $D=D_v$, and let $S=\pi_*D$ denote cycle
pushforward. Then $S$ is an integral Cartier divisor whose class
$H$ is ample and numerically primitive, with $H^3=4$. The map
$f=\pi|_D\colon D\to S$ is the normalization. The surface $D$ is
a smooth del Pezzo surface with $-K_D\sim\HH|_D$ and $K_D^2=4$.
\end{lemma}
\begin{proof}
As $X$ is smooth, $S$ is Cartier. Simple transitivity and the
Galois pullback formula give, as divisors,
\begin{equation}\label{eq:transfer}
 \pi^*S=\sum_{g\in G}gD=\HH .
\end{equation}
Ampleness descends under the finite surjective map $\pi$, and
$24H^3=\HH^3=96$. If $H$ were divisible by $k>1$ in the numerical
divisor lattice, then $k^3$ would divide four. Hence $H$ generates
this rank-one lattice.

Each prime component of $D$ maps finitely onto a prime divisor
whose numerical class is a positive integral multiple of $H$.
Counting multiplicities and generic degrees in $\pi_*D$, these
positive contributions sum to one in units of $H$. Thus $D$ has
one component and maps with degree one onto the reduced divisor $S$.
Since $D$ is smooth, this finite birational map is the normalization.
Adjunction and Lemma~\ref{lem:boundary} give
$K_D\sim D|_D\sim-\HH|_D$. In particular $-K_D$ is ample and has
square four.
\end{proof}

\section{Two spherical sheaves on the same divisor}\label{sec:pair}

Retain the notation of Lemma~\ref{lem:quotient}, and let
$i\colon S\hookrightarrow X$ be the inclusion. We compare the sheaves
\[
 E=i_*f_*\OO_D=\pi_*\OO_D,\qquad A=i_*\OO_S(H).
\]
We suppress closed immersions in direct images when no confusion is
possible. Both sheaves are pure of dimension two, meaning that every
nonzero subsheaf has two-dimensional support. Indeed they are
torsion-free of rank one on the integral surface $S$. For $f_*\OO_D$
this follows from the inclusion into the common function field of $D$
and $S$.

\begin{proposition}\label{prop:classes}
The divisor $S$ is nonnormal and is the unique member of $|H|$.
In rational cohomology,
\begin{equation}\label{eq:chern}
 \ch(E)=\ch(A)=e^H-1,\qquad c_2(X)H=4 .
\end{equation}
In particular $\ch^{H/2}(E)=\ch^{H/2}(A)=H+H^3/24$.
\end{proposition}
\begin{proof}
The Galois fiber product gives
$\pi^*E\simeq\bigoplus_{w\in\mathcal R}\OO_{D_w}$.
By Lemma~\ref{lem:boundary} and the self-intersection formula,
$D_w^2=-\HH D_w$ and $D_w^3=\HH^2D_w$. The Cartier resolutions
of the summands therefore give
\begin{align*}
 \pi^*\ch(E)
 &=\sum_{w\in\mathcal R}\bigl(D_w-D_w^2/2+D_w^3/6\bigr)\\
 &=\HH+\HH^2/2+\HH^3/6=\pi^*(e^H-1).
\end{align*}
Pullback is injective over $\mathbb Q$ since $\pi_*\pi^*=24$.
The formula for $A$ follows from
\begin{equation}\label{eq:section}
 0\longrightarrow\OO_X\longrightarrow\OO_X(H)
 \longrightarrow A\longrightarrow0 .
\end{equation}
Twisting gives $e^{H/2}-e^{-H/2}=H+H^3/24$.
If $S$ were normal we would have $E=\OO_S$, whereas
$H\ch_2(\OO_S)=-2$ and $H\ch_2(E)=2$.

Since $-K_D$ is ample, Kodaira vanishing gives
$H^j(D,\OO_D)=0$ for $j>0$. The finiteness of $\pi$ then gives
$\chi(X,E)=\chi(D,\OO_D)=1$ for the sheaf Euler characteristic.
Hirzebruch--Riemann--Roch on $X$, with $c_1(X)=0$, gives
\[
 1=\frac{H^3}{6}+\frac{c_2(X)H}{12}=\chi(X,\OO_X(H)).
\]
As $H^3=4$, this proves the Chern number assertion.
Kodaira vanishing on $X$ gives $h^0(X,\OO_X(H))=1$.
\end{proof}

\begin{proposition}\label{prop:spherical}
Both $E$ and $A$ are spherical.
\end{proposition}
\begin{proof}
For $E$, flat pullback and adjunction give
\[
 \Ext^j_X(E,E)\simeq
 \bigoplus_{w\in\mathcal R}\Ext^j_{\XX}(\OO_{D_w},\OO_D).
\]
For $w=v$ the Cartier resolution of $\OO_D$ gives
$H^j(D,\OO_D)\oplus H^{j-1}(D,K_D)$, since the defining section
restricts to zero and $\OO_D(D)\simeq K_D$. These groups have the
required dimensions by Kodaira vanishing and Serre duality.

For $w\ne v$ the two surfaces are distinct. An element stabilizing $D$ would fix a general point of $D$
by generic injectivity of $f$, contrary to freeness unless it is
the identity.
Their intersection $C=D_w\cap D$ is empty or a smooth curve by
Lemma~\ref{lem:boundary}. Applying sheaf Hom into $\OO_D$ to the
resolution of $\OO_{D_w}$ gives the complex
$\OO_D\to\OO_D(D_w)$ in degrees zero and one. Its only possible
cohomology sheaf is $\OO_C(D_w)$ in degree one. On $C$ this line
bundle is $\OO_C(-\HH)$, with no sections. Thus the cross terms in
degrees zero and one vanish. Serre duality on $X$ supplies the
remaining self-Ext dimensions of $E$.

For $A$, the resolution \eqref{eq:section} gives
\[
 \Ext^j_X(A,A)\simeq H^j(S,\OO_S)\oplus H^{j-1}(S,\OO_S(H)).
\]
Here $H^0(S,\OO_S)=\CC$ and $H^1(S,\OO_S)=0$ by integrality and
the sequence for $\OO_S$, using Serre duality and Kodaira vanishing on
$X$. Also $H^0(S,\OO_S(H))=0$ by \eqref{eq:section} and
Proposition~\ref{prop:classes}. Again Serre duality on $X$ concludes
the proof.
\end{proof}

\section{Tilt stability and finite \'etale covers}\label{sec:stability}

We combine the minimum denominator argument of
\cite[proof of Lemma~7.2.2]{BMT} with a monotonicity property of
tilt slopes at fixed twist.

\begin{lemma}\label{lem:scale}
Fix $B=\beta H$ on a smooth polarized projective threefold $(X,H)$.
Let $\mathcal G$ be a rank-one torsion-free sheaf on an integral
divisor, viewed as a sheaf on $X$.
\begin{enumerate}
\item If $m(\mathcal G)$ is the least positive value of $m$ on
$\mathcal B_B$, then $\mathcal G$ is tilt-stable for every $\alpha>0$.
\item If $\mathcal G$ is tilt-semistable at $\alpha_0>0$, then
it is tilt-stable for every $\alpha>\alpha_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take a short exact sequence in $\mathcal B_B$
\begin{equation}\label{eq:subobject}
 0\longrightarrow F\longrightarrow\mathcal G\longrightarrow Q
 \longrightarrow0,\qquad F,Q\ne0 .
\end{equation}
Taking ordinary cohomology shows that $F$ is a sheaf in $\mathcal T_B$
and that the sheaf kernel of $F\to\mathcal G$ is
$\mathcal H^{-1}(Q)\in\mathcal F_B$, hence torsion-free.
If $r(F)=0$, the kernel vanishes. Then $F$ has rank one on the
divisor, so $\dim\operatorname{Supp} Q\le1$ and $m(Q)=0$.
If $r(F)>0$, the quotient of $F$ by its torsion has positive
twisted slope, and the torsion contributes nonnegatively to $m(F)$.
Thus $m(F)>0$ in either case.

When $m(Q)=0$ the strict inequality $\nu_\alpha(F)<\nu_\alpha(Q)=+\infty$
holds at every scale. This proves (1), since minimality forces
$m(Q)=0$. Otherwise $r(F)>0$ and $r(Q)=-r(F)$. With $B$ fixed,
the sequence \eqref{eq:subobject} stays in the same heart and
\[
 \frac{d}{d(\alpha^2)}\bigl(\nu_\alpha(F)-\nu_\alpha(Q)\bigr)
 =-\frac{Vr(F)}2\left(\frac1{m(F)}+\frac1{m(Q)}\right)<0 .
\]
Semistability at $\alpha_0$ therefore gives strict inequality at
every larger scale, proving (2).
\end{proof}

\begin{proposition}\label{prop:pushforward}
Let $\pi\colon Y\to X$ be a finite \'etale Galois cover of degree $n$
between smooth connected projective threefolds. Suppose the numerical
divisor lattice of $X$ is generated by an ample class $H$.
Let $j\colon D\hookrightarrow Y$ be an integral divisor with
$\pi_*D\equiv H$, and let $M$ be a rank-one torsion-free sheaf on $D$.
If $n\beta\in\ZZ$, then $\pi_*j_*M$ is tilt-stable at $B=\beta H$
for every $\alpha>0$.
\end{proposition}
\begin{proof}
Write $\HH=\pi^*H$, $\widetilde B=\beta\HH$ and $V=H^3$.
For any object $K$ in the tilted heart on $Y$, the projection formula gives
\[
 \widetilde m(K):=\HH^2\ch_1^{\widetilde B}(K)
 =H^2\pi_*c_1(K)-n\beta V r(K)\in V\ZZ .
\]
Indeed, $\pi_*c_1(K)$ is an integral divisor class on $X$.
Since $\ch_1(j_*M)=[D]$, we have
$\widetilde m(j_*M)=H^2\pi_*D=V$. This is the smallest positive
value, so Lemma~\ref{lem:scale}(1) gives tilt stability on $Y$ at
every positive scale.

For $\mathcal P=\pi_*j_*M$ and $G$ the Galois group, flat base change
gives $\pi^*\mathcal P\simeq\bigoplus_{g\in G}g^*(j_*M)$.
The summands are stable of the same tilt slope since $G$ preserves
$\HH$ and $\widetilde B$. Thus $\pi^*\mathcal P$ is tilt-semistable
at every scale, and so is $\mathcal P$ by \cite[Proposition~6.1]{BMS}.

Give $S=\pi(D)$ the reduced structure. Since
$\pi_*D=\deg(D/S)[S]\equiv H$ and $H$ is primitive, $D\to S$
is birational. Thus $\mathcal P$ has rank one on $S$ and is
torsion-free there, as it embeds in the common function field.
For each $\alpha>0$, apply Lemma~\ref{lem:scale}(2) with $\alpha_0=\alpha/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Sections~\ref{sec:geometry} and~\ref{sec:pair} it remains to prove
stability and check the bounds. Since $\pi_*D=S\in|H|$ and
$24\beta=12$, Proposition~\ref{prop:pushforward} applies to $M=\OO_D$.
The minimum denominator on the cover is $\HH^2D=4$, whereas
$m(\OO_X(H))=2$ on $X$.

By \eqref{eq:chern}, the bounds \eqref{eq:bounds} read
$1/6\le 2\alpha^2/3$ and $1/6<6\alpha^2$. They fail for
$0<\alpha<1/2$ and $0<\alpha\le1/6$, respectively.
At $\omega=H/4$ we have $\alpha^2=1/48$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:comparison}]
It remains to determine stability of $A$. Since
$\OO_X(H)\in\mathcal T_B$ and $\OO_X\in\mathcal F_B$, rotating
\eqref{eq:section} gives a short exact sequence in $\mathcal B_B$,
\begin{equation}\label{eq:triangle}
 0\longrightarrow\OO_X(H)\longrightarrow A
 \longrightarrow\OO_X[1]\longrightarrow0 .
\end{equation}
The outer terms are tilt-stable by \cite[Corollary~3.11(b)]{BMS},
since the twisted first Chern classes of the two line bundles are
$H/2$ and $-H/2$. Their respective slopes are
$1/4-\alpha^2$ and $\alpha^2-1/4$. Thus \eqref{eq:triangle}
destabilizes $A$ for $\alpha<1/2$. At $\alpha=1/2$ it exhibits
$A$ as an extension of stable objects of the same slope, so $A$ is
strictly semistable. Lemma~\ref{lem:scale}(2) gives stability for
$\alpha>1/2$.
\end{proof}

\section{Consequences and comparison with divisor examples}\label{sec:consequences}

\paragraph{The second tilt.}
The weaker bound has a direct interpretation in terms of the
central charge of \cite[\S3.2]{BMT},
\[
 Z_{\omega,B}(F)=-\int_X e^{-i\omega}\ch^B(F),
 \qquad i=\sqrt{-1}.
\]
In the second tilt of \cite[Definition~3.2.5]{BMT}, objects of
$\mathcal B_B$ that are tilt-semistable of slope zero are shifted by
one. Thus $E[1]$ belongs to the proposed heart. At $B=H/2$ and
$\omega=H/4$ one obtains
\[
 Z_{\omega,B}(E[1])=\frac16-\frac18=\frac1{24}.
\]
A stability function must take each nonzero object of the heart to
the open upper half-plane or the negative real axis. Hence the
specific pair of \cite[Conjecture~3.2.6]{BMT} fails on these threefolds.

\paragraph{Comparison with the cover.}
The sufficient condition of \cite[Lemma~3.1]{MS} for the structure
sheaf of a divisor $Y$ on a polarized threefold $(W,L)$ is
\[
 Y^3>\frac{(YL^2)^3}{4(L^3)^2}
       +\frac{3(Y^2L)^2}{4YL^2}.
\]
On $X$ every nonzero effective divisor $Y$ is numerically a positive
multiple of $H$. For $L=H$ the two sides are then equal.
On the cover the four numbers
$(\HH^3,D\HH^2,D^2\HH,D^3)=(96,4,-4,4)$ give $4>3+1/576$.
At twist $\HH/2$, \cite[\S3, (2)]{MS} gives semistability of $\OO_D$
and its translates for $\alpha\ge1/48$. Hence $E$ is semistable
in this range by \cite[Proposition~6.1]{BMS}.
Proposition~\ref{prop:pushforward} gives stability for every $\alpha>0$.

\paragraph{A necessary correction.}
Let $\Gamma$ be a fixed real numerical curve class on $X$.
If every tilt-stable object of slope zero satisfies
\[
 e(F)\le\frac{\alpha^2}{6}m(F)+\Gamma\cdot\ch_1^B(F)
\]
at all positive scales, then taking $F=E$ and letting $\alpha$
tend to zero gives
\[
 \Gamma\cdot H\ge \frac16=\frac{c_2(X)H}{24}.
\]
For $\Gamma=CH^2$ this requires $C\ge1/24$. This is a necessary
condition on a correction of the indicated form, as in
\cite[Question~2.6]{MS} and \cite[Corollary~1.2]{LLPZ}.
The example does not decide whether the endpoint suffices for
other objects.

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify
calculations, and draft and revise the manuscript. The author takes full responsibility for the content
of this paper.

\begingroup
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\small
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{3.5pt plus 1pt}
\raggedright

\bibitem{BMS}
A.~Bayer, E.~Macr\`i and P.~Stellari,
The space of stability conditions on abelian threefolds, and on some
Calabi--Yau threefolds,
\emph{Invent. Math.} \textbf{206} (2016), 869--933.
\doi{10.1007/s00222-016-0665-5}. Numbering as in \ax{1410.1585v2}.

\bibitem{BMT}
A.~Bayer, E.~Macr\`i and Y.~Toda,
Bridgeland stability conditions on threefolds I: Bogomolov--Gieseker
type inequalities, \emph{J. Algebraic Geom.} \textbf{23} (2014), 117--163.
\doi{10.1090/S1056-3911-2013-00617-7}. Numbering as in \ax{1103.5010v2}.

\bibitem{Br}
V.~Braun, The 24-cell and Calabi--Yau threefolds with Hodge numbers $(1,1)$,
\emph{J. High Energy Phys.} \textbf{05} (2012), 101.
\doi{10.1007/JHEP05(2012)101}. Numbering as in \ax{1102.4880v1}.

\bibitem{BCO}
V.~Braun, P.~Candelas and X.~de la Ossa,
Two one-parameter special geometries, preprint (2015),
\ax{1512.08367v1}.

\bibitem{Kos}
N.~Koseki, Stability conditions on product threefolds of projective
spaces and Abelian varieties,
\emph{Bull. Lond. Math. Soc.} \textbf{50} (2018), 229--244.
\doi{10.1112/blms.12132}. Numbering as in \ax{1703.07042v2}.

\bibitem{LLPZ}
C.~Li, Z.~Liu, A.~Perry and X.~Zhao,
Generalized Bogomolov--Gieseker inequalities via Frobenius,
preprint (2026), \ax{2610.18595v1}.

\bibitem{MS}
C.~Martinez and B.~Schmidt, with an appendix by O.~Das,
Bridgeland stability on blow ups and counterexamples,
\emph{Math. Z.} \textbf{292} (2019), 1495--1510.
\doi{10.1007/s00209-018-2149-3}. Numbering as in \ax{1708.08567v2}.

\bibitem{Sch}
B.~Schmidt, Counterexample to the generalized Bogomolov--Gieseker
inequality for threefolds, \emph{Int. Math. Res. Not. IMRN}
2017, no.~8, 2562--2566.
\doi{10.1093/imrn/rnw122}. Numbering as in \ax{1602.05055v1}.

\bibitem{Tel}
S.~Telen, Introduction to toric geometry, lecture notes (2022),
\ax{2203.01690v1}.
\end{thebibliography}
\end{document}